\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.02in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks,pdfauthor={Yan Pei},pdftitle={Welfare stability in two-unit bilateral trade near a candidate worst buyer}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newtheorem{lemma}{Lemma}
\newcommand{\E}{\mathbb E}
\newcommand{\V}{\operatorname{Var}}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ess}{\operatorname{ess\,sup}}
\allowdisplaybreaks
\begin{document}
\begin{center}
{\LARGE\bfseries Welfare stability in two-unit bilateral trade\\[3pt] near a candidate worst buyer\par}
\medskip
Yan Pei \quad $\cdot$ \quad Preprint
\end{center}
\begin{abstract}
A buyer and a seller can trade up to two units at a common price. In the normalized limiting model of Lin et al., we study a neighborhood of their candidate worst buyer. When the buyer's marginal values have separated supports and satisfy explicit moment and endpoint bounds, the supremal welfare ratio against any independent ordered seller with finite mean is at least the candidate constant plus $0.014$ times the variance of the buyer's second marginal body value. The reference profile attains the constant. For each buyer in the class, one price lottery guarantees the same bound simultaneously against all sellers. The proof controls how early the second unit can enter and accounts for the shortfall in gains at suboptimal prices. An interval calculation places the reference buyer inside the class.
\end{abstract}

\section{What can a second unit cost?}
A seller has two units. Raising the price can bring the second unit onto the market just as the buyer stops demanding it. When price changes leave expected gains unchanged, a rise in supply must offset a fall in demand. A seller facing a given buyer need not satisfy this balance. How low can welfare fall when the buyer is near the proposed worst case but the seller is free to change supply at any price?

Giambartolomei and de Keijzer \cite{gd} compare fixed prices across different numbers of units. Lin et al.~\cite{lin} solve the one-unit problem and propose a two-unit constant $\beta=r_{\rm fam}\in(.729080,.729081)$. Their Proposition 13.2 optimizes over a curve family in which the buyer's second marginal is constant. Their Proposition D.8 allows either side to vary while the other stays at the reference law. We vary the buyer in a neighborhood of the reference and allow arbitrary sellers. We first optimize the price separately for each pair of laws. A minimax argument and \cite[Theorem E]{lin} then yield a price lottery depending only on the buyer. We do not claim that a worst seller must equalize gains. The restrictions on buyers leave Conjecture 13.3 open. Our result establishes the budget inequality in \cite[eq.~(66)]{lin} on the class specified below.

\paragraph{The limiting model.}
Following \cite[eq.~(102)]{lin}, take independent nonnegative vectors of seller costs $S_1\le S_2$ and buyer body values $Z_1\ge Z_2$. Values within a vector may be dependent. Each buyer marginal has an additional unit of first moment escaping to infinity. At any fixed price this adds one unit of expected gain whenever the seller accepts. The variance below refers only to the bounded body. Put $T=\ess Z_1$ and assume $T<\infty$, $\E S_2<\infty$. Write
\[
 F_i(x)=\Prob(S_i\le x),\quad H_i(x)=\Prob(Z_i>x),\quad
 X_i(x)=\int_0^x F_i,\quad Y_i(x)=1+\int_x^\infty H_i .
\]
The right limit of expected gains at $x\ge0$ is
\begin{equation}\label{bal}
 P_F(x)=\sum_{i=1}^2(F_iY_i+X_iH_i)(x).
\end{equation}
Indeed under the strict-seller, weak-buyer convention at price $p>0$ one integrates $\ind_{\{S_i<p\}}(1+(Z_i-S_i)\ind_{\{Z_i\ge p\}})$, splitting the difference at $p$. The gain at $p$ is the left limit of \eqref{bal}. Conversely each right limit is approached by prices from above. This identifies the supremum even when no price attains it. Write $D=\sup_{x\ge0}P_F(x)\ge2$ since gains converge to two. We call a profile equalizing if $P_F\equiv2$. Let $S=\E(S_1+S_2)$ and $I=\int_0^T(F_1H_1+F_2H_2)$. Integrating positive differences gives efficient gains $2+I$, hence $W=(S+D)/(S+2+I)$ is the supremal price welfare ratio.

\begin{theorem}\label{main}
Let $\mathcal C$ consist of all such profiles with $Z_2\le b\le Z_1$ almost surely for some $b$. With $a=\E Z_2$ and $M=\E Z_1$, require
\begin{equation}\label{box}
 .80\le a\le.85,\quad M-b\ge.47,\quad M-a\le.50,\quad
 b-a\le.02,\quad T-a\le.72 .
\end{equation}
Then $W\ge\beta+.014\V(Z_2)$. The infimum of $W$ is $\beta$ both on $\mathcal C$ and on its finite-support subclass.
\end{theorem}
Here finite support refers to body and seller distributions in the limiting model. The restrictions are sufficient for our estimates. For instance $Z_2$ may be uniform on $\{.799,.801\}$ and $Z_1$ supported on $\{.801,1.34\}$ with mean $1.28$. The two seller costs can have any ordered joint law independent of this buyer.

\paragraph{Proof strategy.}
First we put a ceiling on gains without requiring all prices to hit it. Section 2 constructs a comparison seller after concentrating the second buyer value at its mean. Section 3 shows that the welfare effect of delaying supply covers the cost of excess early supply. We then establish sharpness and derive a single lottery for each buyer.

\paragraph{Reduction to an upper bound on gains.}
Replace $S_i$ by $\min(S_i,T)$. This leaves $I$ unchanged and preserves $D$ because gains below $T$ are unchanged and the supremum on $[T,\infty)$ of the right limits is two before and after truncation. Lowering $S$ can only lower $W$ since $D\le2+I$. For the truncated seller, mix its vector with $(T,T)$, giving the original truncated vector weight $\lambda=2/D$. Below $T$, the mixed gains are at most two. Put $B_*=\beta+.014\V(Z_2)$. The mixed seller's welfare surplus relative to $B_*$ is
\[
 \lambda[S+D-B_*(S+2+I)]+(1-\lambda)[2T-B_*(2T+2)],
\]
where $S$ now denotes truncated welfare. Indeed the mixed supremum is $2=\lambda D$, and the added vector contributes zero to $I$. The second bracket concerns the added vector at prices below $T$, not its stand-alone optimal price. It is negative since $T\le1.57$ and $B_*>.729$. A nonnegative mixed surplus therefore proves the original bound. For the comparison below, the original seller means this mixed law. Henceforth the seller is supported on $[0,T]$ with $D=2$. Its slack $\sigma(x)=2-P_F(x)$ is nonnegative. It may be strictly positive.

\section{Comparing profiles at a fixed welfare level}
Set $d=(1-\beta)/\beta\in(.37158,.37160)$ and $J=I-dS$. Then
\begin{equation}\label{convert}
 W-\beta=\frac{\beta(2d-J)}{S+2+I},\qquad S+2+I\le2T+2\le5.2.
\end{equation}
We will increase $J$ until reaching the curve family of \cite{lin}. Put
\[
 m=M-a,\quad C=1+M,\quad r=M-b,\quad y=1+r,\quad
 G=\frac2{2+M+a},\quad \eta=\frac{1+a}{C}.
\]
Use $H=H_1$, $Y=Y_1$, $R=Y-1$ and $X=X_1$. Let $g=F_2(0)$, $q=F_2(b-)$ and $\ell=\min(q,G)$. The gain bound at zero gives $F_1(0)\le G+\eta(G-g)$ and $g\le G$.

\paragraph{Rebuilding supply.}
Keep $H$ and set $Z_2=a$. Call the first time the first CDF reaches one the cap time, using $T$ if there is no earlier contact. For any initial second mass $j\in[\ell,G]$, put $F_2=j$ and $F_1=f=(2-j(1+a))/C$ below $a$. For $x\ge a$ define
\begin{equation}\label{greedy}
 X(a)=af,\quad X'=F_1=\min\{1,(2-j-XH)/Y\},\quad F_2=2-YF_1-XH .
\end{equation}
The differential identity for $X$ holds almost everywhere. Use the right-continuous expressions for the CDFs on $[a,T)$ and place any remaining mass at $T$. All ordered marginals below can be coupled by a common uniform quantile independent of the buyer. The ODE has a unique absolutely continuous solution by uniform Lipschitz continuity in $X$. The free first CDF starts at $f+ja/Y(a)$ if $b>a$; when $b=a$ a drop of $H$ at $a$ can only raise this expression. We have $j\le f\le2/C<1$. Until the cap the free value stays positive and its Stieltjes differential is $-X\,dH/Y\ge0$. At first contact the uncapped expression is at least one, so the residual second CDF is at least $j$. After contact, $F_2=1-R-XH$ has differential $-X\,dH\ge0$ and lies between $j$ and one. On $(a,b)$ the free value is at most $2/C<1$, since $a^2\le Y(a)$. Thus $F_2=j$ below $b$. These calculations allow atoms and singular continuous laws, as all differentiated products have a continuous absolutely continuous factor.

\begin{lemma}\label{mass}
Increasing $j$ from $\ell$ to $G$ raises $J$ by at least $.12m(G-\ell)$. The rebuilt profile at $G$ satisfies $J\le2d$.
\end{lemma}
\begin{proof}
On a common tail $[z,T]$ with $H_2=0$, two equalizing profiles with the same $H$ satisfy $\Delta F_2=-Y\Delta X'-H\Delta X$. Since $\int_z^T H\Delta X=R(z)\Delta X(z)+\int_z^T R\Delta X^{\prime}$, integration by parts gives
\begin{equation}\label{tail}
 \Delta J_{[z,T]}=\int_z^T K\Delta X'-dR(z)\Delta X(z),\qquad K=H-2dR\ge0
\end{equation}
for $z\ge a$, since $R(x)\le(T-x)H(x)$. Compare a low and high $j$ differing by $\epsilon>0$. Write $U=(X_{\rm low}-X_{\rm high})/\epsilon$. We have $U(a)=a\eta$ and $U'=\theta(1-HU)/Y$ for a measurable secant slope $0\le\theta\le1$ of the minimum. Variation of constants gives $U\ge0$. For $V=1-HU$ we have $\mathrm d V=-U\,\mathrm d H-H\theta V\,\mathrm dx/Y$. Since $V(a)\ge0$, multiplication by $\exp(\int_a^x H\theta/Y)$ gives $1-HU\ge0$. Hence $0\le U'\le(1-a\eta H)/Y$. Adding the prefix change to \eqref{tail} with $z=a$ gives
\begin{align*}
 \frac{\Delta J}{\epsilon}
 &\ge a(1+d)(1-\eta)+dma\eta-\int_a^T H(1-a\eta H)/Y\\
 &\ge m\left[\frac{a(1+2d+da)}{1+M}-\frac{2+m}{2(1+m)}
 +\frac{a\eta m}{(T-a)(1+m)}\right]>.12m .
\end{align*}
Indeed $\int H/Y=\log(1+m)$ on this interval, bounded by the trapezoid rule for $1/(1+x)$, and $\int H^2/Y\ge m^2/[(T-a)(1+m)]$. For the last inequality substitute $a\ge.8$, $M\le1.35$, $m\ge.47$, $T-a\le.72$.

At $j=G$, let $s$ be the first cap time. If $s<T$, put $h_*=(1-G-R(s))/X(s)$. The two sides of contact give $H(s)\le h_*\le H(s-)$, using the free value with survival one if $s=a$. Replace the tail by height $h_*$ until $T'=s+R(s)/h_*\le T$. This keeps its area, earlier balance and $I$ fixed. On this tail $F_1=1$ and $F_2=G$. The old contribution to $S$ was
\[
 X(s)R(s)+2\int_s^T(x-s)H(x)\,dx .
\]
The replacement minimizes the moment, since old minus new survival multiplied by $x-T'$ is nonnegative and the unweighted difference integrates to zero. Thus $J$ weakly rises. If no cap occurs take $T'=T$.

For completeness set $N=2-G$, $\tau=G/N$, $p=1/(1+m)$, $c=(p-\tau)/2$, $\delta=(p+\tau)/2$, $e_0=1/N$. In the modified profile put $\xi=X/(NY)$ and $P(\xi)=1/Y$ on $[a,T']$, with last coordinate $\xi_0$. Then $\xi(a)=c$, $d\xi/dx=1/Y^2$, $P'=H$, $P(c)=p$, $P(\xi_0)=1$. The change of variables is bi-Lipschitz. Concavity and $F_1=N(P-\xi P')\le1$ imply
\[
 P\le\min\{\xi+\delta,e_0+(1-e_0)\xi/\xi_0\}.
\]
Indeed the final left slope is at least $(1-e_0)/\xi_0$ and all slopes are at most one. Also $a=c/(\tau p)$, $T'=a+\int_c^{\xi_0}P^{-2}$ and
\[
 S=N(T'-\xi_0),\qquad 2+I=2+2Ga-N\log p-N\int_c^{\xi_0}\xi(P'/P)^2\,d\xi .
\]
These are precisely \cite[eqs.~(63)--(65)]{lin}. Proposition 13.2 there and \eqref{convert} complete the proof.
\end{proof}

\section{How early can the second unit enter?}
Write $\mu$ for the original seller's second marginal law restricted to $[0,b)$, including its zero atom. Let $\nu$ be its last $(q-G)_+$ units of mass, splitting an atom if needed. The first $\ell$ units will be compared with the rebuilt mass at zero. We first control what remains.

\begin{lemma}\label{budget}
When $q>G$, put $\mu_0=\mu-\nu$ and $B_0=\int u\,d\mu_0(u)$. Then for $0\le x<b$,
\[
 2.47\nu([0,x])\le G\E[Z_2\ind_{\{Z_2\le x\}}]+2B_0 .
\]
\end{lemma}
\begin{proof}
Only $F_2(x)>G$ needs attention. Compare with the seller that has both CDFs constant at $G$ below $b$. At $x$ its gain equals $2-G\E[Z_2\ind_{\{Z_2\le x\}}]$ since $H_1(x)=1$. For the actual seller,
\[
 X_i(x)-Gx\ge-\int_0^x(G-F_2(v))_+\,dv\ge-B_0 ,
\]
because the CDF of $\mu_0$ is $\min(G,F_2)$ on the prefix. Also $F_i(x)-G\ge\nu([0,x])$ and $Y_1+Y_2\ge2.47$. Substitution in $P_F(x)\le2$ proves the claim. In particular, against a nonnegative decreasing weight the dominating measure consists of $Gz\,dP_{Z_2}(z)$ and an atom $2B_0$ at zero, divided by $2.47$. This follows by integration over level sets.
\end{proof}

\paragraph{The contribution of a single seller cost.}
Let $\Delta$ denote the rebuild at $\ell$ minus the original. Put $B=\Delta X(b)$, $w=(z-u)_+$ and define
\[
 k(u,z)=\frac{b-u}{C-u}+\frac{y w^2}{(C-u)(C-u-w)},\quad
 D_A(u,z)=A k(u,z)-d(b-u)-w .
\]
A unit of second seller mass at $u$ contributes
$\ind_{\{x>u\}}(1+\E[(Z_2-u)\ind_{\{Z_2>x\}}])$ to second gain almost everywhere. Since $(X/Y)'$ is first gain divided by $Y^2$, integrating this contribution against $y/(C-x)^2$ over $(u,b)$ gives $\E k(u,Z_2)$. Tonelli's theorem yields
\begin{align*}
 B&=\int\E k(u,Z_2)\,d\mu(u)-\ell k(0,a)+y\int_0^b\sigma/Y^2,\\
 \Delta J_{[0,b]}&=(1+d)B+\ell(db+a)-\int[d(b-u)+\E(Z_2-u)_+]\,d\mu .
\end{align*}

Let $s$ now denote first contact in the rebuild at $\ell$, or $T$ if absent. On $[b,s)$,
\[
 \Delta X(x)/Y(x)=B/y+\int_b^x(F_2^{\rm old}-\ell+\sigma)/Y^2 .
\]
The part $F_2^{\rm old}-\ell$ is nondecreasing and at least $q-\ell$. Since $H(x)\int_b^x Y^{-2}\le 1/Y(x)-1/y$, differentiation gives
\[
 \Delta X'\ge(q-\ell-HB)/y+\sigma/Y-H\int_b^x\sigma/Y^2 .
\]
To see this, bound the earlier values of $F_2^{\rm old}-\ell$ in the differentiated integral by their value at $x$, and use $(1/Y)'=H/Y^2$. After contact $\Delta X'\ge0$. Set $\kappa=y^{-1}\int_b^s K$ and $A=1+d-dr-y^{-1}\int_b^s KH$. The identity \eqref{tail} now has the extra term $d\int_b^T\sigma$ because $\Delta F_2=\sigma-Y\Delta X'-H\Delta X$. On $[b,s)$ the total coefficient of $\sigma(x)$ after exchanging integrations is
\[
 d+K(x)/Y(x)-Y(x)^{-2}\int_x^s KH
 \ge d-R(x)/(1+R(x))^2>0 .
\]
Indeed $0\le KH\le H$ and $R/(1+R)^2\le1/4<d$. After $s$ the retained coefficient is $d$. The prefix slack has positive coefficient $Ay/Y^2$, since $A\le1+d-dr$, $Ay\ge1+d-dr^2$ and $A\ge1+d-dr-\kappa$. Dropping these nonnegative terms gives
\begin{equation}\label{one}
 \Delta J\ge\int\E D_A(u,Z_2)\,d\mu(u)-\ell D_A(0,a)+\kappa(q-\ell).
\end{equation}

\begin{lemma}\label{gain}
The first $\ell$ units of mass in \eqref{one}, after subtracting $\ell D_A(0,a)$, contribute at least $.567\ell\V(Z_2)+.304\int u\,d(\mu-\nu)(u)$. For $q>G$ the remaining mass together with $\kappa(q-G)$ contributes at least $-.347G\V(Z_2)-.288B_0$.
\end{lemma}
\begin{proof}
For $u<z$,
\[
 \partial_u k=-y/(C-z)+y(C-z-1)/(C-u)^2\ge-1+1.47\cdot.47/2.35^2.
\]
Since $A\le1.197$, $\partial_u D_A\ge.324$. For $u>z$ the derivative is $d-Ay/(C-u)^2\ge-.443$. Continuity at $u=z$ therefore gives
\[
 \E[D_A(u,Z_2)-D_A(0,Z_2)]\ge.324u-.767\E(u-Z_2)_+\ge.304u ,
\]
using $(u-z)_+\le u(b-z)/b$ and $(b-a)/b\le.025$. The exact tangent gap of $D_A(0,z)$ at $a$ is $Ay C(z-a)^2/[(C-a)^2(C-z)]\ge.567(z-a)^2$. Integration proves the first claim.

For the second claim suppose $q>G$, so $\ell=G$. We first show $\kappa\ge.094$. Write $t=s-b$, $v=\int_b^s H\le t$. In the rebuild $X(b)\ge aG\ge.38$ and $F_1$ after $a$ is at least $(2-G-aG)/(1+m)\ge.70$. At contact $R(s)+X(s)H(s)\le1-G\le.524$. Thus
\[
 (.47-v)_+\le r-v\le .524\,\frac{.72-t}{1.10-.30t}.
\]
For $s<T$ this follows by combining $R(s)\le(T-s)H(s)$ with $X(s)\ge .38+.70t$ and $T-s\le .72-t$. The middle term vanishes if $s=T$. Since $R$ is convex, $\int_b^s R\le t(r-v/2)$ and $y\kappa\ge v-.744t(1-v)/2$. The first inequality in the appendix gives $\kappa\ge.094$.

Write $h=b-u$. Since $k\le h(1+h)/(y+h)<1$, we have
\[
 D_A+\kappa\ge .094+1.091 k-.372h-w .
\]
For fixed $h,w$, $k$ decreases with $y$ because its derivative has numerator
$-h+w^2[h(h-w)-y^2]/(y+h-w)^2$ over $(y+h)^2$. Use $y=1.5$. At $y=1.5$ the derivative of $1.091k-w$ in $w$ increases to
$1.091[(1.5+h)/1.5-1.5/(1.5+h)]-1$ at $w=h$. This is negative for $h\le.8$ and at most $.034$ throughout. For $h>.8$ the derivative at $w=.8$ is still negative since $\partial_w k=y[(y+h)/(y+h-w)^2-1/(y+h)]$ decreases in $h$ at fixed $w$. Thus replacing $w$ by $h$ loses at most $.034\cdot.07$ in the lower bound. We obtain $D_A+\kappa\ge-L(h)$ for the increasing weight
\[
 L(h)=[1.372h-1.091h(1+h)/(1.5+h)-.094]_+
       +.00238\ind_{\{h>.8\}} .
\]
Here $L(.87)<.354$ and the appendix verifies
\begin{equation}\label{scalar}
 (.87-h)L(h)\le .347\cdot2.47(h-.02)_+^2 .
\end{equation}
Use Lemma~\ref{budget} with weight $L(b-u)$. At $h=b-z$, $z\le.87-h$ and $(h-.02)_+\le|a-z|$. Consequently
\[
 \int L(b-u)d\nu\le .347G\V(Z_2)+2B_0L(b)/2.47
 \le .347G\V(Z_2)+.288B_0 .
\]
\end{proof}

\section{Sharpness and the role of equalization}
\begin{proof}[Proof of Theorem~\ref{main}]
Lemmas~\ref{mass} and \ref{gain} imply
\[
 2d-J\ge .220\ell\V(Z_2)+.12m(G-\ell)\ge .220G\V(Z_2).
\]
Here the delayed mass coefficient in the excess case is at least $.304-.288>0$. The last inequality uses $\V(Z_2)\le a(b-a)\le.017$ and $m\ge.47$. Since $G\ge2/4.20$, \eqref{convert} yields the claimed coefficient $.014$. The initial truncation and mixture carry this fixed threshold back to every seller.

For sharpness, the appendix locates the minimizing curve of \cite[Proposition 13.2]{lin} strictly inside the buyer bounds with $b=a+.01$. Reverse the construction of Lemma~\ref{mass}. Take $Z_2=a$, $F_2=G$ below $T$ and $F_1=G$, $H_1=1$ below $a$. On the curve use $dx=P^{-2}d\xi$, $H_1=P'$ and $F_1=N(P-\xi P')$. Direct differentiation gives $X=N\xi/P$ with initial value $aG$. Thus $F_1Y+XH=N$ on the curve and $P_F\equiv2$ including the terminal right limit. The initial affine contact ensures separation. These laws attain $\beta$.

Interpolate the free arc by chords with mesh tending to zero and keep the affine contacts. Concavity preserves ordered slopes and makes $P-\xi P'$ nondecreasing from $\delta$ to $1/N$, with $N\delta\ge G$. Right derivatives define step profiles. The values $a,M$ and first contact are fixed. Uniform convergence and bounded almost everywhere convergent slopes imply convergence of the length and both welfare integrals. Thus all sufficiently fine partitions satisfy \eqref{box} and their ratios approach $\beta$.
\end{proof}

\paragraph{A relative neighborhood.}
Suppose the buyer bodies can be coupled with the reference bodies so that each marginal changes by at most $.004$ almost surely. The bounds below imply $Z_2\le a+.008$, $Z_1\ge a+.01$, and both $m$ and $T-a$ change by at most $.008$. Thus $b=a+.01$ works. Uniformly over all independent ordered finite-mean sellers, any sequence here with $W\to\beta$ must have $\V(Z_2)\to0$. The argument transfers a welfare threshold. It does not identify an optimal seller at every buyer law.

\section{A price lottery chosen from the buyer law}
The order of quantifiers matters. Theorem~\ref{main} bounds a supremum separately for each seller distribution. We now obtain one lottery for every seller facing a fixed buyer. In the notation of \cite[Theorem E]{lin}, $\mathcal J^{(2)}_d$ is the least normalized price mass at seller cost charge $d$.

\begin{corollary}
Fix any buyer as in Theorem~\ref{main}. Put $B=\beta+.014\V(Z_2)$ and $d_B=(1-B)/B$. Then
\[
 B\mathcal J^{(2)}_{d_B}(H_1,H_2)\le1 .
\]
There exists a bounded-support price lottery depending only on the buyer law guaranteeing ratio $B$ against every ordered seller. In particular $\beta\mathcal J^{(2)}_d\le1$ on this class.
\end{corollary}
\begin{proof}
Take $0<\alpha<B<1$. For deterministic costs $s_1\le s_2$ the payoff at price $p$ is expected welfare minus $\alpha$ times efficient welfare. The latter welfare is at least two. For any finite mixture of costs, Theorem~\ref{main} thus gives a supremal payoff of at least $2(B-\alpha)$.

Choose $P>T$ so large that $(1-\alpha)P>\alpha(2+2T)$. Every price has nonnegative payoff when $s_2\ge P$, since efficient welfare is at most $s_1+s_2+2+2T$. Restrict attention first to $s_2<P$. Here $P$ weakly dominates every price above $P$. Choose a finite grid including $0,T,P$ such that each open gap has mass less than $(B-\alpha)/T$ under the sum of the two buyer marginal laws. Such a grid follows by taking quantiles of that sum at a smaller mass spacing, retaining repeated quantile locations only once.

Round each price in $(0,P]$ up to the least grid point weakly above it. A price already on the grid stays fixed. Seller acceptance can only increase. Under weak buyer acceptance, a lost body trade requires a buyer value in the open gap, and loses at most $T$ per unit. In particular a value exactly equal to the upper endpoint still trades whenever the seller accepts. The total loss is less than $B-\alpha$, uniformly in seller costs. Thus for any finite mixture on $s_2<P$ there is a grid price with positive expected payoff. On any finite set of such cost pairs the finite minimax theorem supplies a lottery with nonnegative payoff at each pair. Each constraint is linear in the lottery weights even at an atom. These closed constraints on the compact grid simplex have the finite intersection property, so one lottery works simultaneously for all pairs, including those excluded above.

By \cite[Theorem E(iii)]{lin}, $\alpha\mathcal J^{(2)}_{(1-\alpha)/\alpha}\le1$. The budget is finite and convex in its positive parameter by parts (i)--(ii) and partial minimization over the convex compensation set. Hence it is continuous there. Let $\alpha$ increase to $B$ and apply part (iii) again. The same lottery guarantees $\beta\le B$, giving the last assertion. This argument avoids passing to a weak limit of lotteries at price atoms.
\end{proof}

\appendix
\section{Checks on the constants}
All terminating decimals in inequalities are rational.

\paragraph{Tail length.}
Put $w=(.47-v)_+$ and $U(v)=(.524\cdot.72-1.10w)/(.524-.30w)$. The contact bound in Lemma~\ref{gain} gives $v\le t\le U(v)$. For $v\le.47$, feasibility requires
$.30v^2-.717v+.13972\le0$, which excludes $v\le.21$ by monotonicity and substitution. Multiplying $v-.372U(v)(1-v)-.141$ by $.383+.30v$ gives
\[
 .7092v^2-.12047584v-.00202716,
\]
positive and increasing from $.21$ onward. For $v\ge.47$ use $t\le.72$ directly. Therefore $y\kappa\ge.141$ and $\kappa\ge.094$.

\paragraph{Excess mass.}
For $h\le.8$ with $L(h)>0$, multiplying the right side minus the left side of \eqref{scalar} by $1.5+h$ gives
\[
 1.13809h^3+1.8798814h^2-.951592564h+.123184254.
\]
The degree-two remainder after removing the cubic term has positive leading coefficient and negative discriminant. If $L(h)=0$ the bound is immediate. For $.8<h\le.87$ the left side is at most $.07\cdot.354$ and the right side at least $.347\cdot2.47\cdot.78^2$.

\paragraph{Reference location.}
Use the notation $t,p,P_\ell,P_r,q_\ell,q_r,h$ of \cite[eqs.~(99)--(101)]{lin}, suppressing family subscripts. Then
\[
 a=(1/t-1/p)/2,\quad m=1/p-1,\quad
 T-a=(1/p-1/P_\ell)+(q_\ell-q_r)/d+(1/P_r-1)/h.
\]
The middle length follows from $d\omega/d\xi=-d/P^2$. The first is the gap to the lowest first-unit value. For every trial ratio in $[.729080,.729081]$ use the rectangle centered at $(.31782752,.67160135)$ with half-widths $(.00004,.00010)$. With $\mathcal A,\mathcal F$ as in the cited equations, \texttt{certify.py} checks that each component of
$(2.55\mathcal F-\mathcal A,\mathcal F-.058\mathcal A)$ is negative and positive on its lower and upper faces respectively, subdividing each face into 128 intervals. The transformation is invertible. Poincar\'e--Miranda gives a root. The script checks the physical contact and phase inequalities on the rectangle. Lemma D.6 of \cite{lin} identifies this branch uniquely. Outward bounds are
\[
 .82838<a<.82901,\;  .48875<m<.48921,\; 
 .6914<T-a<.7030,\;  .1601<1/p-1/P_\ell<.1613 .
\]
The Python 3 certificate is included in the source of this article. Copy the lines beginning with \texttt{\%PY } at the end of the TeX file, remove the four-character prefix and run with assertions enabled. The script uses intervals with integer endpoints scaled by $10^{24}$. Products and reciprocals round outward and square roots use integer square root. To evaluate $\mathcal I$ in \cite[eq.~(100)]{lin}, integrate the reciprocal quadratic using $\arctan((u-1/2)/\sqrt{C_{\rm f}-1/4})/\sqrt{C_{\rm f}-1/4}$. For $\log x$ use $2\operatorname{atanh}((x-1)/(x+1))$. For each monotone inverse function evaluate the first 72 odd powers at both endpoints. The script checks that the squared argument is below $1/2$, so the absolute series remainder before any outer multiplier is bounded by $2^{-71}$. Only reference location uses this calculation. The lower bound on the entire stated class uses Proposition 13.2 directly.

\paragraph{Methodology and contributions.}
Yan Pei selected the question and directed the investigation and its scope. OpenAI ChatGPT and Codex generated the mathematical arguments, drafted the manuscript, searched the literature and produced the verification code. The reference enclosure uses computer assistance. The interval certificate checks the location of the reference curve conditional on the cited results of Lin et al. The proof has not been independently or formally verified.


\small\begin{thebibliography}{9}
\bibitem{gd} G. Giambartolomei and B. de Keijzer. On the approximation ratio of optimal fixed-price mechanisms for single and multi-unit bilateral trade. \emph{Proceedings of the AAAI Conference on Artificial Intelligence} 40(20), 16946--16953, 2026. \href{https://doi.org/10.1609/aaai.v40i20.38741}{doi:10.1609/aaai.v40i20.38741}.
\bibitem{lin} T. Lin, Y. Shi, K. Dong, J. Li, S. Yu and H. Zhang. The exact welfare guarantee of fixed-price bilateral trade. \href{https://arxiv.org/abs/2609.35888v2}{arXiv:2609.35888v2}, 2026.
\end{thebibliography}
\end{document}